\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage{booktabs}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Coupling monotonicity of the Glauber spectral gap fails in a uniform field},pdfauthor={Yan Ru Pei},pdfkeywords={Ising model, Glauber dynamics, heat-bath dynamics, spectral gap, relaxation time, monotonicity, counterexample, exact certificate}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\sP}{{+}}
\newcommand{\sM}{{-}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Coupling monotonicity of the Glauber spectral gap\\fails in a uniform field}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
For the Ising model on the path \(1-0-2\) with couplings \(J_{01}=\tfrac12\ln 10\), \(J_{02}=\tfrac12\ln w\) and uniform field \(H=\tfrac12\ln 10\), we prove that random-scan heat-bath Glauber dynamics satisfies \(\lambda_2(P_2)>403/500>\lambda_2(P_3)\): raising one ferromagnetic coupling increases the spectral gap from \(0.19010\) to \(0.19629\). This refutes the coupling-monotonicity conjecture as worded by Kargin, whose setting includes external fields. The proof is an exact certificate: by Sylvester's law of inertia, the pivot signs of an exact \(LDL^{\mathsf T}\) factorisation count eigenvalues, and the characteristic polynomials give a second check. Three vertices are the minimum, since on two vertices the gap decreases in the coupling for every field. The zero-field question of Levin, Peres and Wilmer, which goes back to Peres, remains open; we report the scope of a computer search that found no zero-field example.
\end{abstract}

\section{Introduction}

Let \(G=(V,E)\) be a finite connected graph, \(n=|V|\), with couplings \(J_{uv}\ge0\) and fields \(H_v\in\R\). Random-scan heat-bath Glauber dynamics for the Ising measure \(\pi(\sigma)\propto\exp(\sum_{uv\in E}J_{uv}\sigma_u\sigma_v+\sum_vH_v\sigma_v)\) on \(\{-1,+1\}^V\) picks a uniform vertex \(v\) and resamples \(\sigma_v\) from its conditional law. Its transition matrix is \(P=\frac1n\sum_vK_v\), where \(K_v\) is the resampling at \(v\); thus \(P(\sigma,\sigma^v)=\pi(\sigma^v)/\bigl(n(\pi(\sigma)+\pi(\sigma^v))\bigr)\), with \(\sigma^v\) the configuration \(\sigma\) flipped at \(v\). Each \(K_v\) is an orthogonal projection in \(L^2(\pi)\), so \(P\) is self-adjoint and positive semidefinite, with eigenvalues \(1=\lambda_1>\lambda_2\ge\dots\ge0\). Its spectral gap is \(\gap(P)=1-\lambda_2\).

Levin, Peres and Wilmer ask \cite[\S26.1, Question~2, p.~359]{lp17} whether, for the zero-field measure with \(J_{u,v}>0\), ``on any graph the spectral gap is monotone decreasing in each interaction strength \(J_{u,v}\)''. That section takes Glauber dynamics as the chain. Nacu states this conjecture with credit to Peres (personal communication) and proves it for the cycle, for the chain above \cite[Conjecture~2, Theorem~1]{nacu}. The stronger question of \cite[p.~359]{lp17}, whether \(\bar d(t)\) is monotone increasing in each \(J_{u,v}\) at fixed \(t\), was answered negatively by Shmalo \cite{shmalo}: on the four-vertex path with couplings \((2,x,4)\), raising \(x\) from \(1\) to \(2\) lowers \(\bar d(t)\) for \(7\le t\le699\).

Kargin \cite{kargin} uses the setting above, with arbitrary real fields \(H_x\) (p.~1) and the same chain (his eq.~(1)).\footnote{His sum over \(x,y\in V\) must count each edge once for eq.~(1) to be the heat-bath chain; this does not affect monotonicity.} On p.~2 he states the conjecture that, ``for every connected graph \(G\) and every family of non-negative couplings \(J_{xy}\)'', \(\partial\lambda_2/\partial J_{xy}\ge0\) (displayed there). He cites Question~2 on p.~299 of the first edition \cite{lpw09}. His Theorem~1 proves \(\partial\lambda_2/\partial J\ge0\) on the complete graph \(K_n\) when all couplings equal \(J\) and the field is uniform.

We show that Kargin's wording fails with a field, already on three vertices with a uniform field. His Theorem~1 is not contradicted: our path is not complete, and its couplings are unequal. The zero-field question of \cite{lp17} stays open (Section~\ref{sec:remarks}).

\section{The result}\label{sec:result}

\begin{theorem}\label{thm:main}
Let \(G\) be the path \(1-0-2\) with \(J_{01}=\frac12\ln10\), \(J_{02}=\frac12\ln w\) for \(w>0\), and \(H_0=H_1=H_2=\frac12\ln10\). Let \(P_w\) be the random-scan heat-bath chain. Then \(\lambda_2(P_2)>403/500>\lambda_2(P_3)\), so \(\gap(P_3)>\gap(P_2)\). Numerically \(\lambda_2(P_2)=0.8098999\) and \(\lambda_2(P_3)=0.8037080\), so the gaps are \(0.1901001\) and \(0.1962920\).
\end{theorem}

\begin{corollary}\label{cor:deriv}
There is \(J_{02}\in(\frac12\ln2,\frac12\ln3)\) at which \(\lambda_2\) is simple and \(\partial\lambda_2/\partial J_{02}<0\). Hence Kargin's conjectured inequality fails for a connected graph with non-negative couplings and a uniform field.
\end{corollary}

In floating point, the gap increases in \(w\) on all of \((1,3.486)\), that is, for \(J_{02}\in(0,0.6244)\), and peaks at \(0.196836\); only the comparison of Theorem~\ref{thm:main} is certified.

\section{Proof by exact certificate}\label{sec:proof}

\paragraph{Weights and congruence.} Write configurations as \(\sigma_0\sigma_1\sigma_2\). Since \(e^{J(\sigma_u\sigma_v+1)}=e^{2J[\sigma_u=\sigma_v]}\) and \(e^{H(\sigma_v+1)}=10^{[\sigma_v=+1]}\), the measure \(\pi_w\) is proportional to
\[
 W(\sigma)=10^{[\sigma_0=\sigma_1]}\,w^{[\sigma_0=\sigma_2]}\,10^{N_+(\sigma)-1},\qquad N_+(\sigma)=\#\{v:\sigma_v=+1\},
\]
listed in Table~\ref{tab:data}. Then \(P_w(\sigma,\sigma^v)=W(\sigma^v)/\bigl(3(W(\sigma)+W(\sigma^v))\bigr)\) and \(P_w(\sigma,\sigma)=1-\sum_vP_w(\sigma,\sigma^v)\), which are rational for rational \(w\). Let \(D=\operatorname{diag}(W)\). By detailed balance, \(S=D^{1/2}P_wD^{-1/2}\) is symmetric and similar to \(P_w\). For rational \(t\), the matrix \(M_t=D(P_w-tI)=D^{1/2}(S-tI)D^{1/2}\) is rational and symmetric. Its entries are \(M_t(\sigma,\sigma^v)=W(\sigma)W(\sigma^v)/\bigl(3(W(\sigma)+W(\sigma^v))\bigr)\) and \(M_t(\sigma,\sigma)=W(\sigma)(P_w(\sigma,\sigma)-t)\). It is congruent to \(S-tI\), so by Sylvester's law of inertia \cite{sylvester} it has \(\#\{j:\lambda_j(P_w)>t\}\) positive eigenvalues, with multiplicity. Suppose symmetric Gaussian elimination without row exchanges meets only nonzero pivots \(d_1,\dots,d_8\). Then \(M_t=L\operatorname{diag}(d)L^{\mathsf T}\) with \(L\) unit lower triangular. Hence \(\#\{j:\lambda_j(P_w)>t\}=\#\{k:d_k>0\}\), and \(t\) is not an eigenvalue.

\begin{table}[h]
\centering\small\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{l*{8}{r}c}
\toprule
\(k\) & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & \\
\(\sigma_0\sigma_1\sigma_2\) & \(\sP\sP\sP\) & \(\sM\sP\sP\) & \(\sP\sM\sP\) & \(\sM\sM\sP\) & \(\sP\sP\sM\) & \(\sM\sP\sM\) & \(\sP\sM\sM\) & \(\sM\sM\sM\) & \\
\(W(\sigma)\) & \(1000w\) & \(10\) & \(10w\) & \(10\) & \(100\) & \(w\) & \(1\) & \(w\) & \#\(\{d_k>0\}\)\\
\midrule
\(d_k\), \(w=2\) & \(346.3\) & \(-3.631\) & \(-5.385\) & \(-0.8461\) & \(-15.97\) & \(-0.9797\) & \(-0.6317\) & \(+0.05932\) & 2\\
\(d_k\), \(w=3\) & \(536.5\) & \(-3.839\) & \(-7.085\) & \(-1.409\) & \(-15.98\) & \(-1.380\) & \(-0.6788\) & \(-0.03001\) & 1\\
\bottomrule
\end{tabular}
\caption{States (\(k=1+\sum_v2^v[\sigma_v=-1]\)), weights, and pivots of \(M_{403/500}\), rounded.}\label{tab:data}
\end{table}

\paragraph{Inertia counts.} At \(t=403/500\), Table~\ref{tab:data} gives two positive pivots for \(w=2\) and one for \(w=3\). So \(\lambda_1=1\) and \(\lambda_2(P_2)\) exceed \(403/500\), while \(\lambda_2(P_3)<403/500\). This proves Theorem~\ref{thm:main}. As controls, the counts for \(w=2\) and \(w=3\) are \(2\) and \(2\) at \(t=4/5\), and \(1\) and \(1\) at \(t=81/100\). Hence \(\lambda_2(P_2)\in(\frac{403}{500},\frac{81}{100})\) and \(\lambda_2(P_3)\in(\frac45,\frac{403}{500})\).

\paragraph{Second check: characteristic polynomials.} For both values of \(w\), \(\det(xI-P_w)=x(x-1)(3x-1)(3x-2)\,q_w(x)/(9c_w)\). Here \(c_w\) is the leading coefficient of a primitive integer quartic \(q_w\), irreducible over \(\Q\):
\begin{align*}
 q_2(x)&=7470722160342\,x^4-14941444320684\,x^3+10359836812710\,x^2\\
 &\qquad-2850012572967\,x+236056927579,\\
 q_3(x)&=29585508872617152\,x^4-59171017745234304\,x^3+40832689897931360\,x^2\\
 &\qquad-11008952733565904\,x+846561505034465 .
\end{align*}
The factor \(x(x-1)(3x-1)(3x-2)\) is present for every \(w>0\) (a symbolic computation). These polynomials give a proof that uses only integer arithmetic. The integer polynomials \(r_w(y)=500^4q_w((403+y)/500)\) are
\begin{align*}
 r_2(y)&=7470722160342\,y^4+4572081962129304\,y^3+837731203357925268\,y^2\\
 &\qquad+47177774849680377336\,y-95212538591997691898,\\
 r_3(y)&=29585508872617152\,y^4+18106331430041697024\,y^3+3269009710445977467008\,y^2\\
 &\qquad+182393282973314933634816\,y+204757831162949147531712.
\end{align*}
Since \(r_2(0)<0\), \(q_2\) has a root above \(403/500\). That root is an eigenvalue of \(P_2\), and it differs from \(1\) because \(q_2(1)=275159006980\). So \(\lambda_2(P_2)>403/500\). All coefficients of \(r_3\) are positive, so \(q_3\) has no root in \([403/500,\infty)\). The other eigenvalues are \(0,\frac13,\frac23\) and a simple \(1\), so \(\lambda_2(P_3)<403/500\). Sturm counts \cite{sturm} on the degree-\(8\) polynomials agree, and a separately written computation (rational root isolation, \(50\)-digit arithmetic) reproduced these values.

\paragraph{Reproduction.} The ancillary script \texttt{verify\_certificate.py} (Python standard library only) builds \(P_w\) exactly, checks detailed balance, runs the elimination at \(t\in\{\frac45,\frac{403}{500},\frac{81}{100}\}\), computes \(\det(xI-P_w)\) by the Faddeev--LeVerrier recursion, and prints \(q_w\) and \(r_w\). It ends with
{\footnotesize
\begin{verbatim}
#eigenvalues of P > 403/500: 2 at w = 2, 1 at w = 3
CERTIFIED: lambda_2(w = 2) > 403/500 > lambda_2(w = 3), so the gap is larger at w = 3
\end{verbatim}
}

\begin{proof}[Proof of Corollary~\ref{cor:deriv}]
The discriminant \(\Delta(w)\) of \(\det(xI-P_w)\) is rational in \(w\) without poles on \((0,\infty)\). It does not vanish at \(w=2\), since \(q_2\) is irreducible, so its roots are simple and irrational, and the other eigenvalues are \(0,\frac13,\frac23,1\). So \(\Delta\) has finitely many zeros in \([2,3]\). Between consecutive zeros, all eigenvalues are simple, hence real-analytic in \(w\) by the implicit function theorem, and they keep their order. So \(\lambda_2\) is differentiable in \(J_{02}=\frac12\ln w\) there. If \(\partial\lambda_2/\partial J_{02}\ge0\) on all of them, the continuous \(\lambda_2\) would be nondecreasing on \([\frac12\ln2,\frac12\ln3]\), against Theorem~\ref{thm:main}.
\end{proof}

\section{Remarks}\label{sec:remarks}

\paragraph{Mechanism (heuristic).} The field favours \(\sP\sP\) for the strongly coupled pair \(0-1\); the second eigenfunction is largest where \(\sigma_0=\sigma_1=-1\) and nearly zero on \(\sP\sP\sP\) and \(\sP\sP\sM\). So the slow mode is the escape of the pair from \(\sM\sM\). Vertex~\(2\) is polarised by the field: given \(\sigma_0=\sigma_1=-1\), it is \(+1\) with probability \(10/(10+w)\). When \(\sigma_2=+1\), a stronger edge \(0-2\) acts like an extra field on vertex~\(0\). Averaged over \(\sigma_2\), an update at vertex~\(0\) leaves \(\sM\sM\) with probability \(11w/((1+w)(10+w))\). This increases for \(w<\sqrt{10}\approx3.16\), while the true gap peaks at \(w\approx3.486\). In zero field the analogue \(11w/((10+w)(1+10w))\) decreases for all \(w>1\).

\begin{proposition}[two vertices]\label{prop:two}
On \(K_2\) with coupling \(J\ge0\) and any fields \(H_0,H_1\), the heat-bath gap is \((1-\rho)/2\), where \(\rho=\operatorname{corr}_\pi(\sigma_0,\sigma_1)=\sinh2J/\sqrt{(\cosh2J+\cosh2H_0)(\cosh2J+\cosh2H_1)}\). It is strictly decreasing in \(J\).
\end{proposition}

\begin{proof}
\(K_0\) and \(K_1\) project onto the functions of \(\sigma_1\) and of \(\sigma_0\). With \(u,v\) the standardised \(\sigma_1,\sigma_0\), on the complement of the constants \(P=\frac12(K_0+K_1)\) acts as \(\frac12(u\langle u,\cdot\rangle+v\langle v,\cdot\rangle)\): eigenvalues \((1\pm\rho)/2\) on \(\operatorname{span}\{u,v\}\), with \(\rho=\langle u,v\rangle\), and \(0\) on the remaining direction. The formula for \(\rho\) follows from \(\operatorname{Cov}(\sigma_0,\sigma_1)=4(p_{++}p_{--}-p_{+-}p_{-+})\), \(\operatorname{Var}\sigma_0=4p_{+\cdot}p_{-\cdot}\) and \(\cosh(J+a)\cosh(J-a)=\frac12(\cosh2J+\cosh2a)\). Write \(c=\cosh2J\) and \(A,B=\cosh2H_{0,1}\ge1\). Then \(\rho^2=(c^2-1)/((c+A)(c+B))\), and \(\frac{d}{dc}\log\rho^2=\frac{2c}{c^2-1}-\frac1{c+A}-\frac1{c+B}>0\) as \(\frac{c}{c^2-1}>\frac1c>\frac1{c+A},\frac1{c+B}\) for \(c>1\).
\end{proof}

On three and four vertices, field violations are common. On each of the eight connected graphs, \(3000\) samples had couplings log-uniform on \([0.01,3]\) and fields independent uniform on \([-4,4]\), common uniform on \([0,4]\), or independent uniform on \([0,4]\). Counting a sample when \(\partial\log\gap/\partial J_e>10^{-8}\) for some edge (double precision, from \(\partial\lambda/\partial J=\langle f,(\partial P/\partial J)f\rangle_\pi\) for a simple eigenvalue with unit eigenfunction \(f\) \cite[Lemma~3]{kargin}), the counts were \(969\)--\(2302\), \(1790\)--\(2575\) and \(1977\)--\(2834\) of \(3000\), respectively.

\paragraph{Zero field: numerical evidence only.} With the same derivative formula, a sample was flagged when \(\max_e\partial\log\gap/\partial J_e>10^{-9}\) and \(\gap>10^{-9}\). Random couplings in \([0.001,4]\), from six ensembles (uniform, log-uniform, four-level, high-temperature, near-uniform with one free edge), were drawn on all \(142\) connected graphs with \(2\le n\le6\) (\(326{,}600\) samples), all \(853\) with \(n=7\) (\(127{,}950\)), all \(23\) trees and all \(89\) unicyclic and \(236\) bicyclic graphs with \(n=8\) (\(21{,}790\)), and on stars with \(n\in\{6,8,10,11\}\), \(K_8\), \(K_9\), random trees with \(n=9,10\) and random sparse, dense and clustered graphs with \(n=9\) (about \(2.4\times10^4\)). For \(n\ge8\) only the odd sector was computed: in zero field \(\lambda_2\) has an odd eigenfunction, by Nacu's Lemma~3 (credited there to Peres) and spin-flip symmetry \cite{nacu}. Nothing was flagged (the largest positive values, below \(10^{-12}\), are rounding). Local maximisation of \(\partial\log\gap/\partial J_e\) was run over all edges of all connected graphs with \(3\le n\le6\) and of \(54\) graphs with \(n=7\), with \(J_e\in[0.1,4]\) or \([0.1,3]\) (\(1.39\times10^6\) evaluations). The suprema, \(-4.7\times10^{-7}\), \(-3.6\times10^{-7}\) and \(-1.7\times10^{-6}\) for \(n\le5\), \(n=6\) and \(n=7\), were approached only as a weak edge decouples from a strongly coupled cluster. At \(38\) low-temperature points on two cluster families, \(60\)-digit computations gave only negative derivatives.

\paragraph{Normalisations.} The comparison also holds for the rate-one continuous-time chain (gap \(n(1-\lambda_2)=1/\tau_2\) in Nacu's notation \cite{nacu}), the absolute gap (\(=1-\lambda_2\) as \(P\ge0\)) and the lazy chain.

\end{document}